\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\ifdefined\pdfgentounicode
  \input{glyphtounicode}
\fi
\usepackage[english]{babel}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[sc]{mathpazo}
\usepackage{microtype}
\usepackage[width=166mm,top=18mm,bottom=19mm]{geometry}
\usepackage[hidelinks,pdfencoding=auto,psdextra]{hyperref}
\hypersetup{pdftitle={A counterexample to the Gaussian unlinking conjecture},
  pdfauthor={Obayda Julien Assaad},pdfsubject={Probability theory}}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\e}{\mathrm e}
\newcommand{\ii}{\mathrm i}
\newcommand{\dd}{\,\mathrm d}
\newtheorem*{theorem}{Theorem}
\begin{document}
\setlength{\abovedisplayskip}{5pt plus 1pt minus 1pt}
\setlength{\belowdisplayskip}{5pt plus 1pt minus 1pt}
\setlength{\abovedisplayshortskip}{3pt}
\setlength{\belowdisplayshortskip}{4pt}
\noindent\begin{minipage}{\linewidth}
\centering
{\fontsize{16.5}{20}\selectfont\bfseries A counterexample to the Gaussian unlinking conjecture\par}
\vspace{7pt}
{\large\scshape Obayda Julien Assaad\par}
\end{minipage}
\par\bigskip
\noindent\textbf{Abstract.}
The U-conjecture~\cite{Lin,KLR} asserts that two independent polynomials of a standard Gaussian vector depend on disjoint sets of coordinates in some orthonormal basis. We give a counterexample of degrees four and three.

\begin{theorem}
Let $X_1,X_2,X_3,X_4,N_0,N_1,N_2,Y_1,Y_2,Z,L,M$ be independent standard Gaussian variables. Put
\begin{gather*}
 H=X_1^2+X_2^2,\qquad D=X_3^2+X_4^2,\qquad V=(Y_1^2+Y_2^2)/2,\\
 a=X_1X_3-X_2X_4,\qquad b=X_1X_4+X_2X_3,\qquad N=DN_0+\sqrt{2}\,(aN_1+bN_2).
\end{gather*}
Then the polynomials
\[
 P=L(HZ-D+N),\qquad Q=M(Z+V)
\]
are independent, but no orthogonal change of coordinates separates them.
\end{theorem}

\begin{proof}
If two polynomials depend on disjoint coordinates in some orthonormal basis, their gradients are orthogonal. Here $Z$ is the only common coordinate, so
\[
 \langle\nabla P,\nabla Q\rangle=(\partial_ZP)(\partial_ZQ)=LMH\ne0
 \quad\text{almost surely}.
\]

Set $A=HZ-D+N$, $B=Z+V$, $R=H+D$ and $X=(X_1,X_2,X_3,X_4)$. Given $X$, the variables $N,Z$ are independent centered Gaussians. Since $a^2+b^2=HD$,
\[
 \operatorname{Var}(N\mid X)=D^2+2HD=R^2-H^2 .
\]
For $t,s\in\R$ we have $tA+sB=(tH+s)Z+tN-tD+sV$ and
\[
 \operatorname{Var}\big((tH+s)Z+tN\mid X\big)
 =(tH+s)^2+t^2(R^2-H^2)=t^2R^2+s^2+2tsH .
\]
Since $2V\sim\chi^2_2$, $\E\e^{\ii sV}=(1-\ii s)^{-1}$. By independence of $V$ and $(X,Z,N)$,
\begin{align*}
 \E[\cos(tA+sB)\mid X]
 &=\e^{-(t^2R^2+s^2)/2-tsH}\operatorname{Re}\frac{\e^{-\ii tD}}{1-\ii s}\\
 &=\frac{\e^{-(t^2R^2+s^2)/2}}{1+s^2}\,\e^{-tsH}\big(\cos(tD)+s\sin(tD)\big).
\end{align*}
Since $H,D$ are independent $\chi^2_2$ variables, $(R,H)$ has density $\tfrac14\e^{-r/2}$ on $0<h<r$. Thus, given $R=r$, $H$ is uniform on $(0,r)$ and $D=r-H$. For $t\ne0$,
\[
 \frac1r\int_0^r\e^{-tsh}\big(\cos(t(r-h))+s\sin(t(r-h))\big)\dd h
 =-\frac1{tr}\Big[\e^{-tsh}\sin(t(r-h))\Big]_0^r=\frac{\sin(tr)}{tr}.
\]
Averaging over $R$ and extending to $t=0$ by continuity gives
\[
 C(t,s):=\E\cos(tA+sB)=\E\!\left[\e^{-t^2R^2/2}\frac{\sin(tR)}{tR}\right]\frac{\e^{-s^2/2}}{1+s^2}
       =C(t,0)C(0,s).
\]
Since $(L,M)\stackrel{\mathrm{law}}{=}(-L,-M)$ and $(L,M)$ is independent of $(A,B)$, we have $(P,Q)\stackrel{\mathrm{law}}{=}(-P,-Q)$. The joint characteristic function is therefore real. Conditioning on $(L,M)$ and using the independence of $L$ and $M$, we obtain
\begin{align*}
 \E\e^{\ii(tP+sQ)}
 &=\E\cos(tP+sQ)=\E C(tL,sM)\\
 &=\E C(tL,0)\,\E C(0,sM)=\E\e^{\ii tP}\,\E\e^{\ii sQ}.
\end{align*}
Thus $P$ and $Q$ are independent.
\end{proof}

\vfill
\begingroup
\footnotesize
\setlength{\parindent}{0pt}
\noindent\textit{Contributions.} I initiated and directed the search by asking whether the arithmetic of Gaussian moments could reveal the geometry of the gradients from the joint law alone. OpenAI's ChatGPT proposed the polynomials and the characteristic-function argument and assisted in drafting the paper.\par
\smallskip
\renewcommand{\section}[2]{}

\endgroup
\end{document}